\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Products of primes and the prime count in a fixed residue class},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\numberwithin{equation}{section}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\SW}{Siegel--Walfisz}
\newcommand{\cD}{\mathcal D}
\newcommand{\cG}{\mathcal G}
\newcommand{\cL}{\mathcal L}

\newcommand{\st}{\mathop{\sum}\nolimits^{*}}
\newcommand{\ph}{\varphi}
\newcommand{\mh}{\mathfrak h}
\newcommand{\mb}{M_6}
\newcommand{\ex}{\log_x}
\newcommand{\Apx}{\mathcal E}
\newcommand{\res}{\mathcal R}

\newcommand{\mass}{\mathfrak m}
\begin{document}
\begin{center}
{\LARGE\bfseries Products of primes and the prime count\\[3pt]
in a fixed residue class\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Fix a nonzero integer $a$. We sum absolute discrepancies
in the class of $a$ over all moduli coprime to $a$ up to
$x^{1/2+\delta-\varepsilon}$, where $0<\varepsilon<\delta\le1/106$.
Let $Q_r$ indicate products
of $r$ distinct primes all exceeding $x^{1/7}$, counted without
order on $x<n\le2x$. We show that the prime discrepancy can
be recovered to arbitrary logarithmic accuracy from any three
of the five discrepancies for $Q_2,\ldots,Q_6$. For example,
the sum of absolute discrepancies of
$Q_1+6Q_4+36Q_5+150Q_6$ is $O_{a,\delta,\varepsilon,A}(x(\log x)^{-A})$
for every $A>0$.
For moduli up to $\sqrt x\exp(o((\log x)^{6/7}))$ the
corresponding sum for $85Q_1+66Q_2+36Q_3$ is $o(x/\log x)$.

If only unbalanced semiprimes are available, an explicit
nonnegative correction leaves six times the discrepancy
of a set of products of six primes near $x^{1/6}$.
We prove sharp bounds in a sieve model for the cost of
restrictions on the coefficients of two and three primes.
We also characterize all bounded weights on semiprimes
that recover the prime count with error $o(x/\log x)$ in
the model. The estimates for the weighted sums leave open
the corresponding distribution problem for the primes alone.
\end{abstract}

\section{Which products of primes suffice?}\label{sec:question}

Fix a nonzero integer $a$. Let $P$ denote the prime indicator.
For $x<n\le y\le 2x$ write
\[
  D_q(f)=\sum_{x<n\le y} f(n)
       \left(\ind_{n\equiv a\bmod q}
          -\frac{\ind_{(n,q)=1}}{\ph(q)}\right),\qquad
  L=\log x,\quad \ell=\log L.
\]
We take absolute values after forming $D_q$. A star on a sum
over $q$ means $(q,a)=1$. The upper endpoint $y$ is common to
all moduli. For now take
\begin{equation}\label{eq:fixed}
 0<\eps<\delta\le1/106,\qquad
 \alpha=1/6-4\delta/3,\qquad \rho=4/7-\delta^2,
\end{equation}
and write $f\simeq g$ if, for every $A>0$, uniformly in $y$,
\begin{equation}\label{eq:AP}
 \st_{q\le x^{1/2+\delta-\eps}}\abs{D_q(f-g)}
                      \ll_{a,\delta,\eps,A} xL^{-A}.
\end{equation}

\subsect{Choosing three counts}
For $1\le r\le6$ and $b>0$, let $Q_{r,b}$ indicate products of
$r$ distinct primes all exceeding $x^b$, counted without order.
We write $Q_r=Q_{r,1/7}$. Thus $Q_1=P$ in our interval.
There is no other condition on the sizes of the primes.

\begin{thm}\label{th:numbers}
Choose any three distinct $r,s,t$ from $\{2,3,4,5,6\}$.
For the two remaining indices $i,j$ take the unique function
$f(k)=c_1+c_2\,2^k+c_3\,3^k$ with $f(1)=1$ and $f(i)=f(j)=0$.
Then $a_r=f(r)$, $a_s=f(s)$, $a_t=f(t)$ are rational and
\[
                   P+a_rQ_r+a_sQ_s+a_tQ_t\simeq0.
\]
In particular,
\begin{equation}\label{eq:456}
   P+6Q_4+36Q_5+150Q_6\simeq0,\qquad
   P-\tfrac53Q_3-4Q_4-\tfrac{17}3Q_5\simeq0.
\end{equation}
For $0\le h\le0.00015L$ we also have
\begin{equation}\label{eq:sum}
 \st_{q\le\sqrt x\exp h}|D_q(85P+66Q_2+36Q_3)|
                  \ll_a\frac xL\,\frac{(h+\ell)^7}{L^6}.
\end{equation}
\end{thm}

For instance, \eqref{eq:456} gives a sufficient criterion
for arbitrary logarithmic savings using just products of
four, five and six primes. If $h=o(L^{6/7})$,
\eqref{eq:sum} makes an $o(x/L)$ estimate for the weighted
sum of the two product discrepancies equivalent to such an
estimate for the primes. The two discrepancies must be
added with their signs before taking the absolute value
for each modulus. These comparisons alone give no such
estimate for the primes or for an individual product.
The passage to $x^{1/7}$ uses a theorem of Fouvry on
progressions. In the sieve model below the cutoff remains
$x^\alpha$ and we show there that any two counts can fail
to determine the prime count.

Consider now products of two primes in which the smaller prime
is separated from $\sqrt x$ by a fixed power of $x$.
If all such products are well distributed, how small must the
prime discrepancy be? A useful way to approach this question is
to compare the error for primes with a sum of errors for products
of primes. One can try to make the price of leaving out balanced
products as small as possible. We first give a comparison in
progressions. We then determine its cost in a model that retains
only certain sieve estimates.

\subsect{Three ranges for the smaller prime}
For an interval $J$ put $P_J(n)=P(n)\ind_{\ex n\in J}$.
All exponents in the following definitions are to base $x$.
We use
\begin{align}
 V&=(\alpha,(1-\rho)/2+\delta],&
 I&=[1/4-3\delta/2,1/4+3\delta/2],\notag\\
 U&=(\rho/2-\delta,1-\rho+\ex 2],&
 C&=[1/2-\delta,1/2+\delta],                            \label{eq:windows}\\
 S&=P_V,\qquad T=P_I,\qquad R=P_U .\notag
\end{align}
Let $*$ denote Dirichlet convolution and $E$ the indicator of
products of two distinct primes with both exponents in $C$.
The remaining indicator $B_6$ is supported on products of six
distinct primes exceeding $x^\alpha$. Its defining condition is
that \emph{every} product of three of them have exponent in $C$.

\begin{thm}\label{th:comparison}
With $\simeq$ defined by \eqref{eq:AP}, one has
\begin{align}
 P+(\tfrac14 S+\tfrac34 T+R)*P &\simeq 6B_6,              \label{eq:unbalanced}\\
 P+2E+(\tfrac1{12} S+\tfrac13 R)*P &\simeq 2B_6.           \label{eq:positive}
\end{align}
One can remove the sixfold term using three primes. In fact, if
$J_3$ indicates products of three distinct primes with all
three exponents in $U$, then
\begin{equation}\label{eq:thirds}
                 P+(\tfrac34 T+2R)*P+4J_3\simeq0 .
\end{equation}
\end{thm}

In \eqref{eq:unbalanced} all smaller primes are below $x^{0.43}$
for large $x$. In \eqref{eq:thirds} each prime in the products
exceeds or equals $x^{1/4-3\delta/2}$ and none has exponent
in $C$. Thus distribution with arbitrary logarithmic saving for
the three families $T*P$, $R*P$, $J_3$ would imply the same for
the primes. For the weighted sum in \eqref{eq:thirds} there is
an equivalence. There is also a signed comparison using
only products of three primes, given in \eqref{eq:onlytriples} below.

\subsect{Size of the sixfold error}
To see the effect of $B_6$, let $q\sim Q$ mean $Q<q\le2Q$.
Use a second choice of parameters, with $B_0>0$ fixed,
\begin{align}
 \sqrt x L^{-B_0}\le Q\le x^{0.50015},\quad
 v&=\max(0,\log(Q/\sqrt x)),\qquad w=\frac{v+\ell}{L},\notag\\
 \delta&=\frac{v+B_2\ell}L,\qquad \alpha=0.16,\qquad
 \rho=0.57130 .                                            \label{eq:vary}
\end{align}
Here $B_2$ is a sufficiently large fixed constant. Write
\[
                  \Apx(f)=\frac Lx\st_{q\sim Q}|D_q(f)|.
\]
All statements in this range are uniform in $y$.
\begin{thm}\label{th:orders}
In \eqref{eq:vary}, for any given $A$ one can take $B_2$
sufficiently large in terms of $A,B_0$ so that
Theorem~\ref{th:comparison} holds with the sum in
\eqref{eq:AP} taken over $q\sim Q$ and error
$O_{a,A,B_0,B_2}(xL^{-A})$. Moreover, for $B_2$ sufficiently large,
\begin{align}
 \Apx(P+\tfrac32 S*P)&\ll w^4,\label{eq:quartic}\\
 \Apx(P+(\tfrac32 S+\tfrac34 T)*P)&\ll w^5,\label{eq:quintic}\\
 \Apx(B_6)&\ll w^6.                                         \label{eq:sextic}
\end{align}
The constants may depend on $a,B_0,B_2$.
\end{thm}

For instance,
$\abs{\Apx(P)-\tfrac32\Apx(S*P)}\ll w^4$.
An improvement from the cubic bound of \cite[Theorem~1.1]{Profiles}
to $O(w^4)$ is equivalent, in the common range, to that
bound for a single family of unbalanced semiprimes.
The errors in \eqref{eq:unbalanced} and \eqref{eq:positive}
cost only $O(w^6)$ in this normalization, including their
sixfold terms. For $w$ bounded below these power comparisons
have little force. Their content is in the limit $w\to0$.

\subsect{How six factors enter}
Consider six distinct factors of exponent $1/6$ up to small
perturbations, with all triple sums in $C$. When we write the
prime indicator as a convolution logarithm, the coefficient
on six unordered factors is $-5!=-120$. For $S*P$ one can
choose any of the six for the smaller prime, leaving a logarithm
on five factors. This gives $6\cdot4!=144$. For $R*P$ one must
group two factors on the smaller side and four on the other.
The coefficient is $\binom62(-1!)(-3!)=90$. There is no
contribution from $T*P$. Thus the left side of
\eqref{eq:unbalanced} gives
\[
                        -120+144/4+90=6 .
\]
In \eqref{eq:thirds} the three pairs of a perfect matching
contribute $(-1)^3$ each time the matching is used. There are
fifteen matchings, and $-120+2\cdot90-4\cdot15=0$.
The other configurations that must be checked have four or
five factors. The next question is whether a different choice
of smaller primes could remove the 6 without a triple product.
Theorem~\ref{th:minimax} answers this question for arbitrary
coefficients in a precise sieve model.

\subsect{Background}
Bombieri, Friedlander and Iwaniec
\cite[pp.~389--390]{BFII} already isolated terms with four,
five and six factors in their study of primes to large moduli.
For the fixed class problem and the role of the factorization
of the moduli see Maynard \cite[pp.~4--8]{MayI} and
Li \cite[Sections~2 and~4]{LiH}. We use the four regions of
\cite[Proposition~8.1]{Profiles}, where the factors have a lower
bound on their least prime divisor. That preprint also gives
\begin{equation}\label{eq:old}
                  P+3E-\tfrac38 T*P\simeq0
\end{equation}
in the fixed range \cite[Theorem~2.1]{Profiles}.
Our comparison \eqref{eq:unbalanced} avoids $E$ at a cost that
can be measured both in progressions and in the model.
The relation \eqref{eq:positive} is the convex combination of
\eqref{eq:unbalanced} and \eqref{eq:old} that cancels $T*P$.
We use two further inputs in the arithmetic estimates,
a comparison with lifts of residue classes
\cite[Corollary~6.1]{Profiles} and a signed mean theorem of
Drappeau \cite[Theorem~5.1]{Drap}.

For converse questions we start from Ford's construction
for the asymptotic sieve \cite[Section~3]{FordAS} and
the work of Ford and Maynard on prime-producing sieves
\cite[Theorems~6.3 and~6.4, (6.3)]{FM}. They construct
sequences by grouping parts of a factorization.
We shall weight several
partitions of the same six coordinates and then transfer three
of their sums to four new coordinates. This will give two
weights on integers with prescribed signs on every product of
two or three primes. One cancels pointwise on all unbalanced
semiprimes, the other on all balanced semiprimes.
Feng \cite[Theorem~1.1 and Corollary~1.2]{Feng}
studies interpolation and recovery of a singleton in
a continuous model. There the tests integrate over
completions of short lists and the allowed Taylor data
are at nonnegative arguments of a signed generating
polynomial. For the role of the lower cutoff in that
model see \cite{FengFloor}. With the same sign convention
our three evaluations are at $-1,-2,-3$. We instead
have a fixed bound of six parts, impose tests away from
four regions and study coefficients on actual integers.
The converse results in Sections~\ref{sec:grouping}--\ref{sec:rigidity}
are independent of the arithmetic estimates quoted above.

\section{The information retained from the sieve}\label{sec:model}

Put
\[
  H(n)=\ind_{n>1}\ind_{P^-(n)>x^\alpha},
\]
where $P^-$ denotes the least prime factor and $P^-(1)=\infty$.
Since $\alpha\ge49/318$ and $7\alpha>1$, an integer in our
range has at most six such prime factors counted with multiplicity.
Consider ordered factorizations $n=n_1\cdots n_k$ with $H(n_i)=1$.
Write $t_i=\ex n_i$. Call a set of indices \emph{central} if the
sum of the $t_i$ over that set and the sum over its complement
both lie in $C$. The following regions are invariant under
permutations. For their definition only, put $t_1\ge\cdots\ge t_k$.

\begin{center}
\begin{tabular}{ccl}
\toprule
$k$ & Region & Conditions\\
\midrule
4 & mixed & $t_1+t_2>\rho$, all four pairs across
$\{1,2\}$ and $\{3,4\}$ central\\
4 & quarters & all six pairs central\\
5 & five & all four pairs containing index 1 central\\
6 & six & all twenty triples central\\
\bottomrule
\end{tabular}
\end{center}
At $k\le3$ no region is retained. The name of each region
will also denote its condition on tuples of positive real
exponents, with the same lower cutoff $t_i>\alpha$.

\begin{defn}\label{def:tests}
A family of real weights $u=u_x$ on $x<n\le2x$, with
$|u|\le1$, will be said to pass the \emph{block tests} if
\begin{equation}\label{eq:tests}
 \sum_{\substack{x<n_1\cdots n_k\le 2x\\
           (n_1,\ldots,n_k)\in\cD\\
           \text{outside the retained regions}}}
        u(n_1\cdots n_k)\prod_i H(n_i)\ll_A xL^{-A}
\end{equation}
for every $1\le k\le6$ and $A>0$. Here $\cD$ may impose
any fixed number of monomial inequalities
$\prod n_i^{e_i}\le T_0$ with fixed real exponents and variable
thresholds. Strict inequalities are allowed. The bound is
uniform in the thresholds, with constants allowed to depend
on the family, the fixed parameters, the number of cuts and
their exponents.
\end{defn}

The arithmetic input of \cite[Proposition~8.1]{Profiles}
is the estimate for the discarded products with
the sum of absolute discrepancies in place of
\eqref{eq:tests}. We make this use of the input explicit in
Section~\ref{sec:transforms}. The definition does not impose
any relation between $u$ and a residue class. To compare the
questions in the two settings, note that the tests give no
direct bound for the sum of $u$ on the primes. At rank one
they control the sum on \emph{all} integers counted by $H$.

\subsect{Restrictions on the coefficients}
We consider a correction $F=F_x$ to the prime indicator.
It is supported on products of two or three primes, with
no regularity condition. We may set it to zero on multiples
of prime squares, as all witnesses below vanish there.
Use the following four indicators of products of three
distinct primes. Their exponents must be in the listed
intervals in some order. We count each integer once.
\begin{center}
\begin{tabular}{cll}
\toprule
 Indicator & Ranges & Example of the exponents\\
\midrule
 $J_1$ & $V,V$, third unrestricted & $1/6,1/6,2/3$\\
 $J_2$ & $V,U,C$ & $1/6,1/3,1/2$\\
 $J_3$ & $U,U,U$ & $1/3,1/3,1/3$\\
 $J_4$ & $I,I,C$ & $1/4,1/4,1/2$\\
\bottomrule
\end{tabular}
\end{center}
In $J_1$ the third exponent is greater than $1/2+\delta$.
The four supports are disjoint. To quantify how much is lost
by restricting any of these families, fix nonnegative numbers
$B,D_0,A_1,\ldots,A_4$, allowing $+\infty$ for an absent
constraint. Impose
\begin{equation}\label{eq:caps}
 \begin{aligned}
 F&\le B &&\text{on }E,\\
 F&\ge-D_0 &&\text{on }T*P,\\
 F&\le A_i &&\text{on }J_i\quad(1\le i\le4).
 \end{aligned}
\end{equation}
These inequalities apply on the supports of the indicated
functions. There are no other constraints on
the correction, apart from its support. In particular these
bounds allow arbitrary dependence on the individual primes.

\begin{thm}\label{th:minimax}
Let $\mb=\sum_{x<n\le2x}B_6(n)$ and put
\begin{align}
 H_*&=9A_1+6A_2+\tfrac32 A_3,\notag\\
 K&=\max\{0,\ 6-2B-H_*,\ 2-\tfrac{16}3 D_0-4A_4-H_*\}.
                                                            \label{eq:K}
\end{align}
In either parameter range there is a bounded correction
satisfying \eqref{eq:caps} such that for every family passing
the block tests and every $A>0$,
\begin{equation}\label{eq:upper}
 \abs{\sum_{x<n\le 2x}u(n)(P+F)(n)}
                      \le K\mb+O_A(xL^{-A}).
\end{equation}
The correction is nonnegative off $T*P$. Conversely, if $K>0$,
there is a family passing the block tests for which
\begin{equation}\label{eq:lower}
 \sum_{x<n\le 2x}u(n)(P+F)(n)\ge K\mb-O_A(xL^{-A})
\end{equation}
for every correction satisfying \eqref{eq:caps}, uniformly in $F$.
\end{thm}

In the varying range we impose \eqref{eq:tests} at every order
for the chosen width. The upper bound at one order uses only
the tests at that order. The optimal coefficient is meaningful
even when the width shrinks, since $\mb\asymp(x/L)\delta^5$
in that range, as shown in Section~\ref{sec:mass}.

\subsect{Reading the formula}
With no triples, $K=\max(0,6-2B,2-16D_0/3)$.
If $E$ is left out we pay $6\mb$. If all semiprimes are allowed
and the correction must be nonnegative, the cost is $2\mb$.
To remove it we need both $B\ge3$ and $D_0\ge3/8$, attained
simultaneously by \eqref{eq:old}. With $B=0$ and just one of
$J_1,J_2,J_3$ available, the least respective upper bounds
for zero cost are $2/3$, $1$, $4$. With $B=0$ and one common
bound for all triples the threshold is $4/11$.

The lower bound treats the two-prime and three-prime coefficients
as functions on integers. Section~\ref{sec:sets} gives an analogue
when the counts are taken in sets of the same sizes as the
residue classes. Sections~\ref{sec:equations} and \ref{sec:rigidity}
answer a different converse question. Without bounds of the
form \eqref{eq:caps}, which uniformly bounded semiprime
corrections work for \emph{all} families passing the block tests?

\section{Expanding the prime products}\label{sec:transforms}

We use the same calculation in the arithmetic setting and in
the model. In this section a negligible term in a comparison
means a function $f$ for which either of the following estimates
holds in its respective setting.
\begin{enumerate}
\item In progressions the sum of $|D_q(f)|$ with $(q,a)=1$
is $\ll xL^{-A}$, over the moduli of \eqref{eq:AP} or
$q\sim Q$ in \eqref{eq:vary}. The latter assertion is for
any prescribed $A$ upon choosing $B_2$ sufficiently large.
\item In the model $\sum_{x<n\le 2x}u(n)f(n)\ll_A xL^{-A}$
for every family passing the block tests.
\end{enumerate}
We use $\simeq$ for both comparisons. With the above convention
the same proofs give all the comparisons in this section in
both parameter ranges.

\subsect{Two terms we may discard}
The first consists of products of $k$ factors $H$ outside
the retained regions, with any of the restrictions in
Definition~\ref{def:tests}. In the model this is the hypothesis.
For progressions it follows from \cite[Proposition~8.1]{Profiles}
with the two sets of parameters of Section~6 there. Its factors
are rough integers, and it allows fixed monomial cuts before
choosing the partition of the factors. No estimate for an
individual prime factor in place of a general rough factor
is needed here.

The second consists of bounded weights on multiples of
$p^2$ for a prime $p>x^\alpha$. There are $O(x^{1-\alpha})$
such integers. In the arithmetic setting each costs at most
\[
                \tau(|n-a|)+\sum_{q\le x}\frac1{\ph(q)}
                    \ll x^{o(1)}
\]
as $n\ne a$ for large $x$. All multiplicities from the
factorizations below are bounded because at most six primes
are available.

\subsect{The logarithm}
Let $\mathbf e$ be the identity for convolution. On $n\le2x$
the logarithm of $\mathbf e+H$ is
\begin{equation}\label{eq:log}
      \cL(n)=\sum_{k=1}^6\frac{(-1)^{k-1}}k H^{*k}(n)
       =
       \begin{cases}
       1/j& n=p^j,\quad p>x^\alpha,\ j\ge1,\\
       0&\text{otherwise}.
       \end{cases}
\end{equation}
This follows by taking the logarithm of the formal Euler product.
All prime factors in the supports of $E$, $S*P$, $T*P$,
$R*P$ and $J_1,\ldots,J_4$ exceed $x^\alpha$. Hence
we may use \eqref{eq:log} for each prime indicator in
these products, retaining its size restrictions.
After discarding multiples of squares, one
unordered partition of $k$ factors $H$ into groups of sizes
$d_1,\ldots,d_j$ gives the coefficient
\begin{equation}\label{eq:cycles}
                    \prod_{i=1}^j(-1)^{d_i-1}(d_i-1)! .
\end{equation}
Indeed, for each group the $d_i!$ orders apply to a logarithm
with denominator $d_i$. For distinct primes the range
restrictions specify which groupings are allowed. When several
positions have the same restriction we divide out their
orders since the product is counted once. All restrictions
are finite Boolean combinations of the monomial cuts in
Definition~\ref{def:tests}.

Write $N_m,N_c,N_5,N_6$ for the numbers of unordered
factorizations into $H$ in the mixed, quarters, five and six
regions, respectively, with squarefree product. These are
counts of factorizations of a given integer. In particular
$N_6=B_6$, since seven prime factors cannot occur.

\begin{lem}\label{lem:table}
In the sense of the comparisons above, each column is the
corresponding linear combination of the four counts.
\begin{center}
\begin{tabular}{crrrrrrrrr}
\toprule
 & $P$ & $S*P$ & $T*P$ & $R*P$ & $E$ & $J_1$ & $J_2$ & $J_3$ & $J_4$\\
\midrule
$N_m$& $-6$& $4$&$0$&$5$&$2$&$-1$&$-4$&$-1$&$0$\\
$N_c$& $-6$& $0$&$8$&$0$&$3$&$0$&$0$&$0$&$-6$\\
$N_5$& $24$&$-24$&$0$&$-18$&$-8$&$12$&$20$&$3$&$0$\\
$N_6$& $-120$&$144$&$0$&$90$&$40$&$-90$&$-120$&$-15$&$0$\\
\bottomrule
\end{tabular}
\end{center}
\end{lem}
\begin{proof}
Put $\Sigma=\sum t_i$, so $1<\Sigma\le1+\ex 2$.
In the quarters region the three pair sums through $t_i$
add up to $\Sigma+2t_i$ and lie between
$\Sigma-1/2-\delta$ and $1/2+\delta$. Thus each $t_i$ is in $I$.

In the mixed region the two smaller exponents are in $V$.
Indeed $t_1>\rho/2$ and $t_1+t_3\le1/2+\delta$.
The two larger ones are in $U$ since $t_1-t_2\le2\delta$
and $t_1\le1/2+\delta-\alpha$. The sum $t_3+t_4$
is also in $U$ since it exceeds $2\alpha$ and is less
than $\Sigma-\rho$.

In the five region the four smaller exponents differ by
at most $2\delta$ and any three of them have sum in $C$.
The same is true of all exponents in the six region.
Consequently these small exponents satisfy
\begin{equation}\label{eq:sixths}
                         |t_i-1/6|\le5\delta/3
\end{equation}
by comparing a triple sum through $i$ with $3t_i$.
They are in $V$, with pair sums in $U$. In the five region
$t_1\ge1/3-4\delta/3$ by using the smallest exponent,
which is at most $(1/2+\delta)/3$. Also
$t_1\le1/2+\delta-\alpha$, so $t_1$ is in $U$.
These inclusions use $\delta\le1/106$ in \eqref{eq:fixed}
and $\delta\le0.0002$ for large $x$ in \eqref{eq:vary}.

All proper subsums have now been specified by the region
or by the preceding inclusions, except for complements of
sums in $V,I,U$, which exceed $1/2+\delta$.
It remains to apply \eqref{eq:cycles}. For instance, for
$J_2$ in the five region one can select a small exponent
and the largest separately, leaving three to form the central
group. This gives $4\cdot2$ with the factorial in
\eqref{eq:cycles}. Or one can select a small exponent,
then two of the other three small exponents for $U$,
leaving a central pair. This contributes $4\cdot3$.
For $J_2$ at rank six there are $6\binom52$ choices of
a singleton and a pair, each with coefficient $-2$.
Counting the other partitions in the same way gives the table.
\end{proof}

\subsect{Proof of Theorem~\ref{th:comparison} and of \eqref{eq:upper}}
For any fixed $b,c_1,\ldots,c_4$ put
\begin{align}
 s&=\tfrac14-\tfrac b{12}+\tfrac78 c_1+\tfrac7{12}c_2-\tfrac1{16}c_3,
          &j&=\tfrac34-\tfrac38 b+\tfrac34 c_4,\notag\\
 r&=1-\tfrac b3-\tfrac12 c_1+\tfrac13 c_2+\tfrac14 c_3,
          &k_*&=6-2b-9c_1-6c_2-\tfrac32 c_3.                 \label{eq:solution}
\end{align}
The first three rows in Lemma~\ref{lem:table} then cancel in
the following comparison and the last gives $k_*$,
\begin{equation}\label{eq:family}
     P+(sS+jT+rR)*P+bE+\sum_{i=1}^4 c_i J_i\simeq k_* B_6 .
\end{equation}
All $c_i=0$ and $b=0,2,3$ give \eqref{eq:unbalanced},
\eqref{eq:positive}, \eqref{eq:old}, respectively.
Setting just $c_3=4$ and the other four parameters to zero
gives \eqref{eq:thirds}. Two more choices,
$(b,c_1,c_2,c_3,c_4)=(0,2,-3,4,-1)$ and $(3,0,0,0,1/2)$,
give
\begin{align}
             P+2J_1-3J_2+4J_3-J_4&\simeq0,                \label{eq:onlytriples}\\
             P+3E+\tfrac12 J_4&\simeq0.                  \label{eq:onlycentral}
\end{align}

To meet \eqref{eq:caps}, take
\[
 b=\min(3,B,2+8D_0/3+2A_4),\qquad
 c_4=\max(0,b/2-1-4D_0/3).
\]
Then $c_4\le A_4$ and $j\ge-D_0$. Choose $0\le c_i\le A_i$
for $1\le i\le3$ such that
\[
          9c_1+6c_2+\tfrac32 c_3=\min(H_*,6-2b).
\]
All values between zero and $H_*$ are available, with only
finite values needed. Since $c_3\le4-4b/3$ and
$c_1\le(6-2b)/9$, we have $s,r\ge0$. This gives
$k_*=K$, proving \eqref{eq:upper} by $|u|\le1$.
It also proves the comparison part of Theorem~\ref{th:orders}.

\subsect{A local version with two primes near the sixth}
There is a second way to remove the sixfold term without
using any balanced semiprimes. Put
\[
 W=V\cap[1/6-5\delta/3,1/6+5\delta/3],\qquad
 W'=V\cap[1/6-11\delta/3,1/6+11\delta/3].
\]
Write $J'$ for the number of ordered representations
$n=p_1p_2p_3$ by distinct primes with
$\ex p_1\in W,\ \ex p_2\in W'$ and
$|\ex(p_1/p_2)|\le2\delta$. Then
\begin{equation}\label{eq:local}
       P+(\tfrac23 S+\tfrac34 T+\tfrac23 R+\tfrac16 P_W)*P
                   +\tfrac13 J'\simeq0.
\end{equation}
Indeed, compare with $b=c_2=c_3=c_4=0$, $c_1=2/3$
in \eqref{eq:family}. At ranks five and six all small
exponents lie in $W$ and any two differ by at most
$2\delta$. At rank four mixed let $m$ be the number of small
exponents in $W$. If one is in $W$, the other is in $W'$.
The coefficient of $P_W*P$ is $2m$ and that of $J'$ is
$-m$ by \eqref{eq:cycles}. The dependence on $m$ therefore
cancels. Neither term contributes on the quarters.
This proves \eqref{eq:local}.

\section{The successive powers of the width}\label{sec:progressions}

We prove the remaining assertions of Theorem~\ref{th:orders}.
Our starting point is the following estimate in
\eqref{eq:vary},
\begin{equation}\label{eq:rows}
 \Apx(N_m)\ll w^3,\quad
 \Apx(N_c)\ll w^4,\quad
 \Apx(N_5)\ll w^5,\quad
 \Apx(N_6)\ll w^6 .
\end{equation}
The same proof works with a fixed number of monomial cuts
on the ordered factors in a row. Write $N_*$ for one of
these nonnegative counts, and $M(N_*)$ for its mass on
$x<n\le2x$.

\subsect{Mass of a row}
On a dyadic interval of scale $T_0\gg x^{0.16}$ the number
of integers counted by $H$ is $O(T_0/L)$. Fix all prime
factors but the largest and use the prime counting upper
bound, noting that the other prime factors have bounded
harmonic sum and bounded number. Thus a tuple of $k$ dyadic
intervals meeting the product condition gives $O(x/L^k)$
tuples of factors.

In the mixed region the two largest exponents differ by
at most $2\delta$, and so do the two smallest. There are
$O(L(\delta L)^2)$ choices of intervals. One can give the
largest dyadic index and the two differences, since the total
logarithm is fixed up to $O(1)$. In the other three rows
all exponents are prescribed up to $O(\delta)$, and
$k-1$ dyadic indices suffice up to a bounded number of
choices. As $\delta\asymp w$, we obtain
\begin{equation}\label{eq:rawmass}
 \frac Lx M(N_*)\ll w^j,\qquad
       j=2,3,4,5\quad\text{respectively}.
\end{equation}

\subsect{Separating the variables}
For logarithmic savings, use a grid of intervals of ratio
$1+L^{-D_1}$ inside dyads, including all defining conditions
in the list of cuts. The cost of the boundary boxes is
$O(xL^{-A})$ after choosing $D_1$ sufficiently large. Indeed
$O(xL^{-D_1+O(1)})$ tuples meet them by fixing all but a
variable with nonzero exponent in the boundary monomial.
Its length is of polynomial size. The multiplicity of
a product is bounded. Cauchy's inequality applied to
$\tau(|n-a|)+\sum_{q\le x}1/\ph(q)$ and the second moment
of the divisor function give the assertion. This argument
is uniform in the thresholds. For the other boxes choose
larger powers of logarithmic saving to pay for their number
$L^{O(D_1)}$. Square factors may be dropped or restored
by Section~\ref{sec:transforms}.

\subsect{Absolute error on part of the moduli}
Put
\begin{equation}\label{eq:good}
 Y=\exp(v+\delta L)L^{B_3},\quad Z=x^{0.013},\qquad
 \cG=\{q\sim Q:p\Vert q\text{ for some prime }Y<p\le Z\}.
\end{equation}
For $B_2$ and then $B_3$ sufficiently large, one has
\begin{equation}\label{eq:goodtwo}
 \st_{q\in\cG}|D_q(N_*)|\ll xL^{-A},\qquad
 \mh:=\st_{\substack{q\sim Q\\ q\notin\cG}}\frac1{\ph(q)}
                                      \ll w.
\end{equation}
Here is the application of \cite[Corollary~6.1, (6.6)]{Profiles}
giving the first estimate. On each box choose a central
partition and take the products in its two parts as new
variables, of dyadic scales $M,N$ with $MN\asymp x$.
Each scale lies between $\sqrt x\exp(-\delta L)$ and
$\sqrt x\exp(\delta L)$ up to constant factors.
Both coefficient sequences have bounded multiplicity.
Each part has a factor that is necessarily prime, since
its exponent is below $2\alpha$. In the mixed region take
one small factor on each side, in the five region group
the largest with one of the four smaller ones, and in
the other regions take any central partition.

In particular the \SW\ condition of
\cite[(5.1)]{Profiles} holds for either sequence, with the
auxiliary coprimality condition there. Fix all factors but
the indicated prime. In a reduced class modulo $r$, the
required estimate, with an additional condition $(n,d)=1$,
has error $O_A(N\tau(d)^{O(1)}L^{-A})$ on the $N$ side.
For $r$ larger than a sufficiently large power of $L$, use
bounded multiplicity and the elementary count in a progression.
For smaller $r$, the prime lies in an interval and the
\SW\ theorem applies after inversion of the fixed factors
coprime to $r$. The primes removed by $d$ cost $O(\tau(d))$
per fixed tuple, which is admissible since the prime scale
is at least a fixed power of $x$. Summing the prime-scale
errors costs a bounded factor from the remaining variables
in their boxes. For the classical prime estimates used here
see \cite[Chapters~5 and~7]{IK}.

For the parameter $MN$ the quoted result permits
\[
  Y\ge\max(1,Q/\min(M,N))(\log(MN))^{B'},\qquad
  Z\le(MN)^{0.014}
\]
for sufficiently large $B'$.
The scales are between $(MN)^{0.48}$ and $(MN)^{0.52}$,
and the lower logarithmic margin for $Q$ can be enlarged
by one in its exponent to absorb bounded factors.
Since $Q/\min(M,N)\ll\exp(v+\delta L)$, \eqref{eq:good}
meets these requirements for $B_3$ large enough.
Take the reductions of the same $a$ for all compatible
classes in that corollary. A modulus counted more than
once only increases the upper bound.
The second estimate of \eqref{eq:goodtwo} follows from
\cite[Lemma~11.2, (11.2)]{Profiles}, which allows all
moduli in the complementary set.

\subsect{Signed error on all moduli}
There is a fixed $\eta_0>0$ such that when $Q\le x^{1/2+\eta_0}$,
\begin{equation}\label{eq:signed}
                           \st_{q\sim Q} D_q(N_*)\ll_A xL^{-A}.
\end{equation}
This time take the smallest factor on each box as a prime
variable of scale $N$, with $x^{0.16}\ll N\ll x^{1/4}$, and
combine all other factors into the variable of scale $M$.
Use Drappeau \cite[Theorem~5.1, pp.~23--24]{Drap} with
$a_1=a$, $a_2=1$ and conductor cutoff $R_0=L^{D_2}$.
For his sufficiently small fixed $\eta>0$,
\[
 (MN)^\eta\le N\le Q^{2/3-\eta},\qquad (MN)^{1/4}\le Q .
\]
Choose $\eta_0$ smaller than half his positive upper margin
for the exponent of $Q$. Then $|a|$ and $R_0$ also satisfy
the power bounds there. With the principal term replaced by
the projection onto all characters of conductor at most $R_0$,
the signed estimate is $O(xL^{O(1)}/R_0)$ per box.
Choose $D_2$ after the grid losses.

To restore the principal term, there are $O(R_0^2)$
nonprincipal characters to handle for each $q$.
Use the \SW\ theorem for the inducing primitive character
on the prime interval. Primes excluded in the induction
divide $q$, and only a bounded number in our range can do so.
The saving can be taken arbitrarily large after $D_2$ is fixed.
Bound the other variable trivially, insert $1/\ph(q)$ and
sum on $q\sim Q$. This proves \eqref{eq:signed}.
It is important that this signed sum uses the whole dyadic
range with $(q,a)=1$.

\subsect{Conclusion}
Write $t_+=\max(t,0)$. Since $N_*$ is nonnegative,
$(-D_q(N_*))_+\le M(N_*)/\ph(q)$. The identity
$|t|=2(-t)_++t$ and \eqref{eq:goodtwo}, \eqref{eq:signed}
give
\begin{equation}\label{eq:twice}
        \st_{q\sim Q}|D_q(N_*)|\le 2\mh M(N_*)+O_A(xL^{-A}).
\end{equation}
Together with \eqref{eq:rawmass} this gives \eqref{eq:rows}
for $Q\le x^{1/2+\eta_0}$. For larger $Q$ we have
$w\ge\eta_0$. Apply Shiu's theorem \cite[Theorem~1]{Shiu}
on $(x,2x]$ to the multiplicative indicator of integers
with least prime factor exceeding $x^{0.16}$. Its prime
reciprocal sum is bounded, and it satisfies the growth
conditions uniformly. As $q\le 2x^{0.50015}$, this gives
$O(x/(\ph(q)L))$ per reduced class. Bounded multiplicity
and \eqref{eq:rawmass} now suffice.

Finally Lemma~\ref{lem:table} gives
\[
 P+\tfrac32 S*P\simeq -6N_c-12N_5+96N_6,\qquad
                   \tfrac34 T*P\simeq 6N_c .
\]
This and \eqref{eq:rows} complete the proof of
Theorem~\ref{th:orders}.

\section{Counting by the number of prime factors}\label{sec:numbers}

We prove Theorem~\ref{th:numbers}. The key simplification is
to use products with at most three rough factors before
expanding any logarithm. The cutoff on individual primes
can then be lowered in progressions.

\subsect{Three colors suffice}
For $m=1,2,3$ we have in both
settings of Section~\ref{sec:transforms}
\begin{equation}\label{eq:colors}
                    \sum_{r=1}^6 m^r Q_{r,\alpha}\simeq0 .
\end{equation}
Indeed, on squarefree integers the sum equals
$(\mathbf e+H)^{*m}$. Each prime can be assigned independently
to one of $m$ positions. Every resulting term in the convolution
expansion has at most three factors $H$ and there is no
retained region at these ranks. Multiples of prime squares
are negligible as before.

If $i,j$ are the two omitted indices in $\{2,3,4,5,6\}$,
take the unique function
\[
           f(k)=c_1+c_2\,2^k+c_3\,3^k,\qquad
                  f(1)=1,\quad f(i)=f(j)=0 .
\]
A nonzero function of this form has at most two real zeros,
by Rolle's theorem since the derivative has at most one
zero unless it vanishes identically. Thus interpolation is
possible, and $c_1,c_2,c_3$ are rational by the linear
system. Combining \eqref{eq:colors} gives
\begin{equation}\label{eq:three}
              P+\sum_{k\in\{r,s,t\}}f(k)Q_{k,\alpha}\simeq0 .
\end{equation}
For example, to omit 2 and 3 take $f(k)=3-3\cdot2^k/2+3^k/3$.
It has values $6,36,150$ at $4,5,6$. To omit 4 and 5,
the nonzero values are $1,66/85,36/85,216/85$ at
$1,2,3,6$, respectively.

\subsect{Changing the cutoff in progressions}
For $2\le r\le6$ in the arithmetic setting,
\begin{equation}\label{eq:lowercut}
                        Q_{r,1/7}\simeq Q_{r,\alpha}.
\end{equation}
The difference has smallest prime $p$ with
$x^{1/7}<p\le x^\alpha$. Separate all prime variables
on the grid of Section~\ref{sec:progressions}, including
the order constraints. Multiplicities are still bounded,
and the cost of repetitions is $O(x^{1-1/7+o(1)})$.
On each box isolate $p$ on scale $N$ and group the
remaining variables on scale $M$, with $MN\asymp x$.
The prime interval satisfies \SW\ as before.

For \eqref{eq:fixed} apply Fouvry \cite[Th\'eor\`eme~1]{Fou84}
in the form stated on p.~25 of \cite{FRunbalanced} in
the proof of Proposition~8.1(iii). With $\nu=\ex N$
we have $1/7-O(1/L)\le\nu\le\alpha+O(1/L)$, so
\[
 \min\big((1+\nu)/2,\,5/8-3\nu/4\big)
                          \ge 1/2+\delta-O(1/L).
\]
Putting $x'=MN$, we see that $Q$ is below both
$\sqrt{Nx'}$ and $N^{-3/4}(x')^{5/8}$ by a power of $x$ for dyads
of moduli up to the bound in \eqref{eq:AP}.
The lower polynomial bound for $N$ and the smallness
condition on the fixed $a$ both hold with the loss in
the exponent chosen sufficiently small compared with
$\eps$. For \eqref{eq:vary} one may use
\cite[Proposition~8.1(iii), (57)]{FRunbalanced} directly,
since $0.16<101/630$ and $0.5002<53/105$.
Take logarithmic savings after all the grid and dyadic
losses. This proves \eqref{eq:lowercut}. The argument
does not require ruling out products of seven primes at
the new cutoff. The coloring was used at $\alpha$ only.
It follows that \eqref{eq:three} holds for $Q_k=Q_{k,1/7}$
in progressions, giving the first assertions of
Theorem~\ref{th:numbers}.

\subsect{Summing the dyadic estimates}
In \eqref{eq:vary} take the indices $2,3,6$.
Applying \eqref{eq:lowercut} and then discarding the
complement of the retained six region gives
\[
            85P+66Q_2+36Q_3\simeq-216Q_{6,\alpha}
                                      \simeq-216B_6 .
\]
Indeed the six rough factors are necessarily prime.
Theorem~\ref{th:orders} bounds the normalized mean
absolute discrepancy of the left side by $O(w^6)$.
The important point for summation is that the left
side is independent of the dyad of moduli.

For $q\le\sqrt x L^{-B_0}$ one has arbitrary logarithmic
saving by taking $B_0$ sufficiently large. Use
Bombieri--Vinogradov \cite[Theorem~17.1]{IK} for $P$ and the multiplicative
large sieve for the products as in \cite[Section~6, (6.5)]{Profiles}.
For clarity, group each product on the grid into two
nonempty parts, with a prime interval on one side and
both scales at least a constant times $x^{1/7}$.
For primitive conductors of size $U_0$ the large sieve
bound after Cauchy's inequality is
\[
        L^{O(1)}(x/U_0+\sqrt x\,U_0+\sqrt{xM}+\sqrt{xN}).
\]
This handles conductors above a sufficiently large
power of $L$, and \SW\ on the prime interval handles
smaller nonprincipal conductors. The auxiliary
coprimality condition is treated as in
Section~\ref{sec:progressions}. This gives, for example,
$O_a(xL^{-12})$ after fixing the grid and $B_0$.
Starting with upper endpoint $\sqrt x\exp h$ leaves
$O(h+\ell)$ dyads to treat by Theorem~\ref{th:orders},
enlarging $B_0$ by one for the last dyad if necessary.
On these dyads $w\le(h+\ell)/L$. This proves
\eqref{eq:sum}.

\section{Constructing weights on integers}\label{sec:grouping}

We turn to the converse statements. A weight attaining
\eqref{eq:lower} must remain invisible to all the tests in
\eqref{eq:tests}. At the same time its values on two primes
must have very specific signs since some of the coefficients
in \eqref{eq:caps} have no lower or upper bound. We meet
both requirements by assigning masses to partitions of at most
six labelled coordinates.

\subsect{Two ways of grouping coordinates}
Take $k$ labels, $1\le k\le6$. For partitions of $[k]$,
write $\pi\le\sigma$ when $\pi$ refines $\sigma$. Give each
partition $\pi$ a bounded real weight $\lambda_\pi$ depending only
on the sizes of its blocks. Set
\begin{equation}\label{eq:mobius}
 c_\sigma=\sum_{\pi\le\sigma}\lambda_\pi
     \prod_{B\in\sigma}(-1)^{n_B-1}(n_B-1)!,
 \qquad n_B=\#\{A\in\pi:A\subseteq B\}.
\end{equation}
Then $\sum_{\sigma\le\tau}c_\sigma=\lambda_\tau$.
Indeed, for each block of $\tau$ the inner sum over groupings
of $m$ blocks of $\pi$ counts permutations of $m$ objects
with their signs by their cycle partitions. This is zero
unless $m=1$. This form of M\"obius inversion explains the
same factorials in \eqref{eq:cycles} and \eqref{eq:mobius}.
Write $c_{d_1,\ldots,d_r}$ for the common value when the
block sizes of $\sigma$ are $d_1,\ldots,d_r$.

Take a symmetric real Borel function $h_k(\mathbf y)$ supported
where $y_i>\alpha$ and $1<\sum_i y_i\le1+\ex 2$.
We use the measure
\begin{equation}\label{eq:nu}
       \dd\nu_k=\frac{h_k(\mathbf y)}{k!}
                       \prod_{i=1}^k\frac{\dd y_i}{y_i}.
\end{equation}
The functions may depend on $x$ and will be uniformly bounded
and of bounded variation in each coordinate separately, with
variation $O(L^d)$ for some fixed $d$, uniformly in the
remaining coordinates.
Values on faces are taken according to the given inequalities.

For squarefree $n=p_1\cdots p_r$, set $t_i=\ex p_i$ and put
\begin{equation}\label{eq:integer}
 u(n)=\sum_{\substack{d_i\ge1\\\sum d_i=k}}
      c_{d_1,\ldots,d_r}\prod_{i=1}^r\frac{t_i}{d_i!}
      \int_{\sum_{j=1}^{d_i} y_{ij}=t_i\ (1\le i\le r)}
         h_k(\mathbf y)\,
         \frac{\prod_i\prod_{j<d_i}\dd y_{ij}}
              {\prod_{i,j} y_{ij}} .
\end{equation}
When only the discrete partition has weight, equal to one,
$c_{d_1,\ldots,d_r}/\prod_i d_i!=(-1)^{k-r}/\prod_i d_i$,
giving the integral formula of Ford
\cite[(3.4), (3.5), (3.8)]{FordAS} on the chosen support.
Allowing other partitions will let us prescribe cancellations
on selected products of primes.

In \eqref{eq:integer} eliminate the last coordinate in each group. On a
singleton the factor $t_i$ cancels its own denominator.
Symmetry makes the order of the primes immaterial.
Put $u=0$ on all other integers. This construction is
bounded uniformly for bounded $h_k$ and $\lambda_\pi$,
since the number of terms is bounded and the denominators
are bounded below. For sharp constants we will check
$|u|\le1$ separately.

\begin{lem}\label{lem:group}
Assume that for every $\mathbf y$ with $h_k(\mathbf y)\ne0$
and every $\pi$ with $\lambda_\pi\ne0$, the sums over
the blocks of $\pi$ belong to a retained region at rank
$|\pi|$. Then \eqref{eq:integer} satisfies \eqref{eq:tests}.
\end{lem}
\begin{proof}
For each of the $H$ factors in the test, use an ordered list
of primes divided by the factorial of its length. Repetitions
in or between lists may be admitted in the formula
\eqref{eq:integer} with error $O(x^{1-\alpha})$,
by counting multiples of squares. Replace each prime sum
by the measure $x^t\dd t/t$ in its exponent. The total
error is $O_A(xL^{-A})$ for every $A$.
Indeed, with the other variables fixed, the monomial
restrictions give a bounded number of intervals. With
the variables of integration in \eqref{eq:integer} also
fixed, varying $t_i$ changes just one of the $y_{ij}$.
The variation bound and partial summation thus allow
the prime number theorem with any logarithmic saving.
The error in one prime variable is at most that saving
times $2x$ divided by the product of the other prime
variables. These have bounded harmonic cost for either
sums or integrals since all are at least $x^\alpha$.

In the resulting integrals each factor $t_i$ cancels
the denominator of the prime measure. Integrating over
$t_i$ undoes the elimination of one $y_{ij}$ with unit
Jacobian. Label the coordinates in all ways with factor
$1/k!$. There are $k!/\prod d_i!$ distributions of the
labels among an ordered list of prime groups of prescribed
sizes. Within each $H$ factor the factorial already introduced
removes the order of its prime groups.

Thus a partition $\tau$ of the labels among the prescribed
$H$ factors contributes an integral of
$x^{\sum y_i}\dd\nu_k$, restricted by the test on the block
sums of $\tau$, multiplied by
$\sum_{\sigma\le\tau}c_\sigma=\lambda_\tau$.
The prime groups are the blocks of $\sigma$ in this sum.
By hypothesis no nonzero term survives the restriction
to the complement of the retained regions.
\end{proof}

We will also use this integration with one or two prime
groups left in the test instead of the $H$ factors.
For example, the sum on primes alone equals
$c_k\int x^{\sum y_i}\dd\nu_k+O_A(xL^{-A})$,
where $c_k$ denotes the one-block coefficient. For products
of two distinct primes the terms are indexed by unordered
bipartitions, each with its coefficient from
\eqref{eq:mobius}. A symmetric condition on the two primes
becomes the same condition on the two sums of coordinates.

\section{Two weights attaining the lower bounds}\label{sec:witnesses}

\subsect{Removing every unbalanced semiprime}
Take $h_6$ to be the indicator of the six region with
$y_i>\alpha$ and $1<\sum_i y_i\le1+\ex 2$.
Give weight $1,1/2,1/5$ respectively to each partition of
types $1^6,2\,1^4,2^2 1^2$ and zero to all others.
For the second type the doubleton gives the largest exponent,
and pairing it with any singleton gives a central triple
of coordinates. For the third type the two doubletons
are largest, have combined sum above $4\alpha>\rho$,
and all mixed pairs are central. Thus Lemma~\ref{lem:group}
applies.

The coefficients of \eqref{eq:mobius}, with juxtaposition
denoting the list of sizes, are
\begin{center}
\begin{tabular}{c*{11}{c}}
\toprule
Sizes & $6$ & $51$ & $42$ & $33$ & $411$ & $321$ & $222$ &
$3111$ & $2211$ & $21111$ & $1^6$\\
\midrule
$c$ & $6$ & $0$ & $0$ & $-\frac15$ & $-\frac35$ & $-\frac1{10}$
 & $-\frac1{10}$ & $\frac12$ & $\frac15$ & $-\frac12$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
The two zero entries determine the choices of the two
smaller partition weights. For a $51$ split one obtains
$24-30+6=0$, and for $42$ the result is $6-9+3=0$.
The one-block coefficient is $-120+15\cdot24/2-45\cdot6/5=6$.

Call the resulting function on integers $u_6$.
To check the bound in Definition~\ref{def:tests}, put
$\beta=1/6+5\delta/3$. By \eqref{eq:sixths} the coordinates
are in $(\alpha,\beta]$, where $\beta/\alpha\le58/49<6/5$.
The intervals $(d\alpha,d\beta]$ for $1\le d\le6$ are
disjoint. At most one composition in \eqref{eq:integer}
can contribute. For $d\ge2$ the cost of a group of size
$d$ on bounding $h_6$ by 1 is at most
\begin{equation}\label{eq:cost}
            \frac{\beta}{\alpha}
                \frac{\log^{d-1}(\beta/\alpha)}{(d-1)!}.
\end{equation}
Indeed, use $t_i/d\le\beta$, bound the last reciprocal
by $1/\alpha$, and integrate the others over the full
interval. The table gives $|u_6|\le1$, with the stronger
bound $0.21$ for fewer than six primes, including the
factor 6 on a group of size six. On $B_6$ we have $u_6=1$.

On products of two primes, $u_6$ is nonpositive and
vanishes off $E$. On products of three primes it is
nonpositive and vanishes off $J_1,J_2,J_3$, by the
splits $411,321,222$, respectively. These signs already
suffice for one of the two lower bounds.

\subsect{Removing every balanced semiprime}
For the other lower bound, a positive contribution on
$T*P$ will be useful, but the contribution on $E$ must
vanish. A weight from the quarters region contributes on
both. To get exact cancellation on $E$ we match the
distributions of three pair sums with those of three
triple sums.

Use six coordinates as above. Write
\[
 \Sigma=\sum_i y_i,\qquad
 A=y_1+y_2+y_3,\quad B'=y_1+y_2+y_4,\quad D'=y_1+y_2+y_5 .
\]
Map them to the four coordinates
\begin{equation}\label{eq:map}
 t=(v',A-v',B'-v',D'-v'),\qquad
                 v'=(A+B'+D'-\Sigma)/2 .
\end{equation}
Their sum is $\Sigma$, and their six pair sums are
$A,B',D'$ and the complements of these three.
They therefore belong to the quarters region and each
coordinate of $t$ is in $I$.

Define $\nu_4$ as $2/3$ times the image of $\nu_6$
by \eqref{eq:map}, averaged over permutations of the
four output coordinates. To specify $h_4$ everywhere,
take the density by integrating in $y_1,y_2$ with $t$
fixed and use \eqref{eq:nu}. The absolute determinant from
$(y_3,\ldots,y_6)$ to $(\Sigma,A,B',D')$ is 1, and from
$t$ to $(\Sigma,A,B',D')$ it is 2. Hence
\begin{equation}\label{eq:smallh}
 0\le h_4(t)\le
   \frac23\frac{4!}{6!}\cdot 2\,
   (1/4+3\delta/2)^4\frac{(\beta-\alpha)^2}{\alpha^6}<0.013 .
\end{equation}
For the last inequality take $\alpha\ge49/318$ and
$\delta\le1/106$. The required variation bound follows by
keeping $y_1,y_2$ fixed in the integral. The inequalities
are linear and all denominators are bounded away from zero.

Take only the discrete partition of four labels with
weight 1, so that \eqref{eq:mobius} gives the coefficients
in \eqref{eq:cycles}. Let $u_4$ be the resulting weight.
It satisfies \eqref{eq:tests} by Lemma~\ref{lem:group}.
The ratio of endpoints of $I$ is at most $28/25$. This
again separates the possible group sizes. After including
the factorials from \eqref{eq:cycles}, each group of size
$d\ge2$ costs at most $(28/25)\log^{d-1}(28/25)<1$,
by the argument for \eqref{eq:cost}. Thus
$|u_4|\le0.013$, and
\[
                         u_+=u_6+u_4
\]
still has modulus at most 1, since $u_4$ vanishes for more
than four primes. We still have $u_+=1$ on $B_6$.

\subsect{Pointwise cancellation}
For distinct primes of exponents $s,t$, divide
\eqref{eq:integer} by $2st$. The result is the sum over
unordered bipartitions of the coefficient $c_{j,k-j}$
times the density at $(s,t)$ of the image of $\nu_k$ under
the two block sums, averaging over both orientations.
This follows directly by counting the $\binom kj$ choices
of the first block in the oriented sum.

For $s,t\in C$, the ten partitions into triples give
$10(-1/5)=-2$ times the density from $(A,\Sigma-A)$
under $\nu_6$. The three partitions of four labels into
pairs give $3\cdot1\cdot2/3=2$ times the same density.
Indeed $A,B',D'$ and their complements have the same joint
distribution with $\Sigma$ by symmetry. These comparisons
hold at every pair $(s,t)$, including boundary values.
For each density eliminate one coordinate in each block
as in \eqref{eq:integer}. On fixing $s,t$ the two successive
integrations for the composed map amount to a linear
substitution and Fubini's theorem on the fiber with
those sums. The determinant is the same as for the total
change of variables since the two sum coordinates are
unchanged. This argument uses the given indicator in
every section, without modifying a density on an exceptional
set.

It follows that $u_+$ vanishes on $E$. Off $E$ its only
two-prime values are on $T*P$, where they are nonnegative
by $c_{3,1}=2$ for the four-coordinate weight.
On three primes it adds only a nonpositive contribution
on $J_4$ by $c_{2,1,1}=-1$.

\subsect{Proof of \eqref{eq:lower}}
The sums against our two weights are as follows, in units
of $\mb$ and with additive error $O_A(xL^{-A})$ in each
unnormalized sum.
\begin{center}
\begin{tabular}{crrrrrrr}
\toprule
& $P$ & $E$ & $T*P$ & $J_1$ & $J_2$ & $J_3$ & $J_4$\\
\midrule
$u_6$ & $6$ & $-2$ & $0$ & $-9$ & $-6$ & $-3/2$ & $0$\\
$u_+$ & $2$ & $0$ & $16/3$ & $-9$ & $-6$ & $-3/2$ & $-4$\\
\bottomrule
\end{tabular}
\end{center}
Both weights vanish on $S*P$ and $R*P$.
Use \eqref{eq:unbalanced} for $u_6$ and \eqref{eq:positive}
for $u_+$, then \eqref{eq:old} to obtain the first three
columns. The last four follow from \eqref{eq:family}
with just one $c_i=1$ and the other parameters zero.
Equivalently, for the first three triple products multiply
the numbers $15,60,15$ of partitions of six labels by
$-3/5,-1/10,-1/10$. For $J_4$ multiply the six partitions
of four labels of type $211$ by $-2/3$.

All two-prime and three-prime values outside these
supports are zero. On the supports the pointwise signs
just proved allow us to replace $F$ by its corresponding
upper or lower bound in \eqref{eq:caps}. Choose $u_6$
or $u_+$ according to the positive term attaining
\eqref{eq:K}. This proves \eqref{eq:lower} and completes
Theorem~\ref{th:minimax}.

\section{Why two counts alone do not suffice in the model}\label{sec:few}

The argument with colors in Section~\ref{sec:numbers} used
only the block tests of ranks one to three. Could the tests
involving more factors reduce the number of counts required
in \eqref{eq:three}? Here we keep the model cutoff $\alpha$.
The change to $1/7$ in \eqref{eq:lowercut} used a separate
arithmetic estimate.

\begin{thm}\label{th:counts}
For any distinct $r,s\in\{2,3,4,5,6\}$ there is a family
passing the block tests such that
\begin{equation}\label{eq:twocounts}
    \sum_{x<n\le y}u(n)Q_{j,\alpha}(n)\ll_A xL^{-A}
                     \quad(j=r,s,\quad x<y\le2x)
\end{equation}
for every $A$, yet $|\sum_{x<p\le2x}u(p)|\gg\mb$.
When $r,s\le5$, the best upper bound for this absolute
value under \eqref{eq:twocounts} and the block tests
is $|f(6)|\mb+O_A(xL^{-A})$, where $f$ is the interpolant
for $r,s,6$. It is attained to the indicated accuracy.
\end{thm}
\begin{proof}
For the upper bound combine \eqref{eq:three} with
$Q_{6,\alpha}\simeq B_6$ in the model.
For the construction, keep $h_6$ of Section~\ref{sec:witnesses}
and give weights $v_6,v_5,v_4$ to the same three types
$1^6,2\,1^4,2^2 1^2$, respectively. The support argument
for Lemma~\ref{lem:group} is unchanged. For $1\le j\le6$
the sum on $Q_{j,\alpha}$ up to $y$ is
\begin{equation}\label{eq:momentmatrix}
 \left(\mathsf M\begin{pmatrix}v_6\\v_5\\v_4\end{pmatrix}\right)_j
       \int_{x^{\sum y_i}\le y}x^{\sum y_i}\dd\nu_6+O_A(xL^{-A}),
 \quad
 \mathsf M=\begin{pmatrix}
 -120&360&-270\\
 274&-750&495\\
 -225&525&-270\\
 85&-150&45\\
 -15&15&0\\
 1&0&0
 \end{pmatrix}.
\end{equation}
Indeed, sum \eqref{eq:mobius} over $\sigma$ with $j$
blocks and integrate as in Lemma~\ref{lem:group}.
For a fixed partition into $m$ blocks, summing over
its coarsenings with $j$ blocks amounts to counting
permutations of $m$ objects with $j$ cycles, with sign.
These are the coefficients of $z(z-1)\cdots(z-m+1)$.
There are $1,15,45$ partitions of the allowed types.
At $y=2x$ the integral in \eqref{eq:momentmatrix} is
$\mb+O_A(xL^{-A})$ by using the last row with $v_6=1$.

Any three rows of $\mathsf M$ are independent.
Indeed its columns are independent by the last three
rows, and orthogonal to $(m^j)_{1\le j\le6}$ for $m=1,2,3$.
A nonzero combination vanishing on three rows would be
supported on at most three coordinates and orthogonal
to all three geometric vectors, impossible by the same
interpolation argument as before.
Choose a nonzero vector orthogonal to rows $r,s$.
Its pairing with the first row is nonzero.
Scaling by a fixed small constant ensures $|u|\le1$,
which proves the first assertion.

For exact attainment with $r,s\le5$, take $v_6=1$ and
solve for the other two weights. The entries in the last
row below are the resulting absolute prime coefficients.
\begin{center}
\begin{tabular}{c*{6}{c}}
\toprule
$(r,s)$ & $(2,3)$ & $(2,4)$ & $(2,5)$ & $(3,4)$ & $(3,5)$ & $(4,5)$\\
\midrule
$v_5$ & $277/425$ & $661/900$ & $1$ & $19/25$ & $1$ & $1$\\
$v_4$ & $332/765$ & $151/270$ & $476/495$ & $29/45$ & $10/9$ & $13/9$\\
$|f(6)|$ & $216/85$ & $33/5$ & $216/11$ & $102/5$ & $60$ & $150$\\
\bottomrule
\end{tabular}
\end{center}
To verify $|u|\le1$ without scaling, use \eqref{eq:cost}
and the disjointness of the intervals $(d\alpha,d\beta]$.
At rank five the coefficient is $v_5-1$, of modulus at
most 1. For the other ranks divide $c_\sigma$ by the contribution
from the discrete partition. With $d_i$ the block sizes
of $\sigma$, the quotient equals
\[
 1-v_5\sum_{d_i\ge2}\frac{d_i}2+
 v_4\left(\sum_{d_i\ge4}\frac{d_i(d_i-3)}8+
          \sum_{\substack{i<j\\d_i,d_j\ge2}}\frac{d_i d_j}4\right).
\]
Choose one pair in a block, two disjoint pairs in the same
block, or one pair in each of two blocks in \eqref{eq:mobius}.
For example the same-block coefficient is
$3\binom{d_i}4/((d_i-1)(d_i-2))$.
The two sums multiplying $v_4$ total at most
$(\sum d_i)^2/8=9/2$. The quotient has absolute value
at most $1+3+13/2$. Multiplying by the factorial product
and \eqref{eq:cost} gives at rank $j\le4$ a bound of
$(1+3+13/2)(0.21)^{6-j}<1$, since
$(58/49)\log(58/49)<0.21$. This proves the claimed
attainment.
\end{proof}

\section{How many products of six primes remain?}\label{sec:mass}

For $\Sigma>0$ let $\Omega_6(\Sigma)$ be the set
$y_i>\alpha$, $\sum y_i=\Sigma$, with every triple sum
in $C$. Define
\[
  \mass(\alpha,\delta)=\frac1{120}\int_{\Omega_6(1)}
                \frac{\dd y_1\cdots\dd y_5}{\prod_{i=1}^6y_i}.
\]
\begin{prop}\label{prop:mass}
In both ranges we have
\begin{equation}\label{eq:masses}
 \frac{6L}x\mb=\mass(\alpha,\delta)+O(\delta^4/L).
\end{equation}
As $\delta\to0$, the leading terms are
\[
 \mass(1/6-4\delta/3,\delta)=\frac{25893}{25}\delta^5+O(\delta^7),
 \qquad
 \mass(0.16,\delta)=\frac{5184}5\delta^5+O(\delta^7).
\]
\end{prop}
\begin{proof}
Replace the six ordered prime sums by integrals as in
Lemma~\ref{lem:group}, dividing by $6!$. Set
$z=x^{\sum y_i-1}$. The factor $x^{\sum y_i}\dd y_6$
becomes $x\dd z/L$. Thus the left side in
\eqref{eq:masses} is the average, for $1<z\le2$, of
the corresponding integral on $\Omega_6(1+\ex z)$,
up to $O_A(L^{-A})$ for every $A$.
By \eqref{eq:sixths} the first five coordinates vary in
intervals of length $O(\delta)$. The boundaries that
move with $z$ shift by $O(1/L)$ and have nonzero
normal in these five coordinates. The change in volume
is $O(\delta^4/L)$, and the change in density on the
intersection costs $O(\delta^5/L)$.

On the section of sum 1 put $y_i=1/6+\delta z_i$,
order $z_i$ increasingly and set $g_j=z_{j+1}-z_j$.
The largest three must have sum at most 1 in the $z$
coordinates. By complementation this suffices for
all triple constraints. The lower bound $z_1>-4/3$
in the fixed range gives the second of the inequalities
\[
 \begin{split}
      g_1+2g_2+3g_3+2g_4+g_5&\le2,\\
     5g_1+4g_2+3g_3+2g_4+g_5&<8 .
 \end{split}
\]
For $\alpha=0.16$ and $\delta\le0.0002$ the lower
cutoff does not restrict the first simplex.
The Jacobian from the gaps to the first five coordinates
of $z$ is $1/6$, since $\sum z_i=0$. Including $6!$
orders, the first simplex gives volume
\[
           \frac{6!}6\frac{2^5}{5!\cdot12}=\frac83 .
\]
The second linear form takes values $0,10,4,2,2,2$ at
the vertices. Cutting off the vertex at 10 thus removes a
relative volume $2^5/(10\cdot6\cdot8^3)=1/960$.
Finally $\prod y_i^{-1}=6^6(1+O(\delta^2))$ since
$\sum z_i=0$. This gives both constants.
\end{proof}

The proof also gives $\mb\asymp(x/L)\delta^5$ in
\eqref{eq:vary} since $\delta L\to\infty$ and a fixed
neighborhood of the origin on $\sum z_i=0$ satisfies
the strict inequalities in the scaled coordinates.

\section{Sets of prescribed size and the factor of two}\label{sec:sets}

One can ask whether the signed estimate \eqref{eq:signed}
and the information on $\cG$ allow an improvement to
\eqref{eq:twice}. We describe precisely a setting in which
the factor of two is sharp. The sets in the construction
may depend on the proposed correction and may be chosen
separately for different moduli. Thus a proof
using the condition $q\mid n-a$ more fully could give
a different result.

Take \eqref{eq:vary} with $w\to0$, keep \eqref{eq:good}
and $\mh$ from \eqref{eq:goodtwo}, and use $y=2x$.
Then
\begin{equation}\label{eq:badmass}
               \mh\asymp_a w,\qquad
               \mb\mh\asymp_a (x/L)w^6 ,
\end{equation}
with the fixed parameters of \eqref{eq:vary} and
\eqref{eq:good} understood in the constants.
For the lower bound on $\mh$ take $q=rp$ with
$r\le\exp(\delta L/4)$ coprime to $a$ and $p\sim Q/r$
prime. The large prime is unique and exceeds $Z$, and
$r<Y$. The prime number theorem gives
$\sum_{p\sim Q/r}1/p\gg1/L$. Summing $1/r$ supplies
$\gg_a\delta L$. The upper bound and the second estimate
follow from \eqref{eq:goodtwo} and Proposition~\ref{prop:mass}.

For each $q\sim Q$ coprime to $a$, let $\mathcal A_q$ be
a set of integers in $(x,2x]$ coprime to $q$, of size
$\#\{x<n\le2x:n\equiv a\bmod q\}$. Define
\[
  D_q^*(f)=\sum_{x<n\le2x}f(n)
     \left(\ind_{n\in\mathcal A_q}
                  -\frac{\ind_{(n,q)=1}}{\ph(q)}\right).
\]
Consider the following estimates at a fixed order $A>10$.
Each quantity listed must be $O(xL^{-A})$.
\begin{enumerate}
\item The sum of $|D_q^*|$ on each discarded product in
Definition~\ref{def:tests}, with the same uniformity, summed
over the moduli. On multiples of squares of primes
$>x^\alpha$, bound the sum of both positive measures in
$D_q^*$, also summed over the moduli.
\item The sum of $|D_q^*(B_6)|$ over $q\in\cG$, and the
absolute value of the signed sum of $D_q^*(B_6)$ over all
the moduli in the dyadic range.
\end{enumerate}
By Sections~\ref{sec:transforms} and \ref{sec:progressions}
the actual residue classes meet these requirements for
$B_2$ and then $B_3$ sufficiently large.

\begin{thm}\label{th:sets}
Under these requirements the correction used to prove
\eqref{eq:upper} satisfies
\begin{equation}\label{eq:upperstar}
     \st_{q\sim Q}|D_q^*(P+F)|\le 2K\mb\mh+O_A(xL^{-A}).
\end{equation}
Conversely, for $K>0$ and any given family of uniformly
bounded corrections satisfying \eqref{eq:caps}, there are
sets of the prescribed sizes meeting the requirements
and satisfying
\[
       \st_{q\sim Q}|D_q^*(P+F)|\ge(2-o(1))K\mb\mh .
\]
\end{thm}
\begin{proof}
For the upper bound repeat \eqref{eq:family} with the
chosen correction and apply the proof of \eqref{eq:twice}
to $B_6$. The two stated requirements suffice.

For the converse take $u=u_6$ or $u_+$ as in
\eqref{eq:lower}. On $B_6$ this weight is 1. Off $B_6$
we have $|u|\le C_0\delta$ with an absolute constant $C_0$.
Indeed all six coordinates for $u_6$ satisfy
\eqref{eq:sixths}, so grouping any two in a prime entails
an integration over length $O(\delta)$. The integration
in two variables leading to \eqref{eq:smallh} also gives
$h_4\ll\delta^2$ by \eqref{eq:sixths}, even with the
constant cutoff $0.16$.

Put $T_0=1/(C_0\delta)$ and take $\theta_q=0$ on $\cG$.
Run through the other moduli in increasing order. Take
$\theta_q=T_0$ when the preceding partial sum of
$\theta_r/\ph(r)$ is nonpositive, and $-1$ otherwise.
This keeps the sum over every interval of moduli bounded
in absolute value by
$2(T_0+1)\max_{q\sim Q}1/\ph(q)\ll x^{-0.49}$.
Separating the two nonzero values gives
\begin{equation}\label{eq:amplify}
        \st_{q\sim Q}\frac{|\theta_q|}{\ph(q)}
          =\frac{2T_0}{T_0+1}\mh+O(x^{-0.49})
          =(2-o(1))\mh .
\end{equation}

First use the following inclusion probabilities in place of
the indicators of $\mathcal A_q$,
\begin{equation}\label{eq:prob}
           \frac{\ind_{(n,q)=1}}{\ph(q)}(1+\theta_q u(n)).
\end{equation}
They belong to $[0,1]$ for large $x$. In the discrepancy
for any bounded function, removing $(n,q)=1$ in the term
with $u$ costs $O(x^{1-\alpha})$ before multiplication by
$|\theta_q|/\ph(q)$, since only primes exceeding $x^\alpha$
can intervene and $q$ has boundedly many such prime divisors.
Thus the block tests follow from \eqref{eq:tests} and
\eqref{eq:amplify}. The signed sum follows from the
partial sum bound and the restriction to $\cG$ gives zero.
The square multiples have $u=0$ and have negligible mass.
Finally \eqref{eq:lower} and \eqref{eq:amplify} give the
desired lower bound for these measures.

Take independent Bernoulli variables with means
\eqref{eq:prob}. For a fixed $q$ and a given bounded test,
the variance of its sum is $O(x^{1/2+o(1)})$.
A deviation above $x^{0.35}$ in absolute value has
probability at most $2\exp(-x^{0.18})$ for large $x$.
For example, for centered summands $X_i$ use
$\mathbb E\exp(tX_i)\le\exp(O(t^2\mathbb E X_i^2))$
at $t=\pm x^{-0.16}$ and multiply.
We apply this to $P+F$, the square multiples, $B_6$, the
cardinality and all the block tests. The last have bounded
multiplicity. Their cuts are half-spaces on lists of at most
$(2x)^6$ tuples of logarithms. A single cut has polynomially
many traces on this finite list. Indeed the affine coefficients
and threshold are parameters in at most seven dimensions,
and the signs are constant on the cells of a hyperplane
arrangement. The number of cells is at most
$\sum_{i=0}^7\binom Ni$ for $N$ hyperplanes by induction
on adding one hyperplane. A threshold can be perturbed
to handle equality on a finite list. Intersections of up to
$\lfloor L\rfloor$ cuts therefore give $\exp(O(L^2))$ tests.
The discarded region is imposed separately. A union bound
gives a realization satisfying all the deviation bounds.
Their total cost per test is $O(Qx^{0.35})$.

The expected size for $q$ is
$x/q+O_D((x/\ph(q))L^{-D})$ for every $D>0$.
This follows from the one-factor test on $u$, which vanishes
off the support of $H$, the coprimality estimate above
and elementary counting of integers coprime to $q$.
Adjust each cardinality to the prescribed value $x/q+O(1)$
by adding or removing eligible integers. There are
$\gg x\ph(q)/q$ candidates in all.
The cost summed over the moduli is $O_D(xL^{-D})$
for every $D$ for each bounded test. By \eqref{eq:badmass}
this preserves the claimed lower bound.
\end{proof}

\section{The equations for a weight on semiprimes}\label{sec:equations}

For the rest of the paper fix $\delta$ and take
\eqref{eq:fixed}. Suppose we want a correction on semiprimes
alone, with no sign constraint, that works for every family
passing the block tests. We first keep only the proportions
of the logarithms. We will then show how the resulting equations
control general coefficients on integers.

\subsect{Four open regions}
For this section use the four regions of
Section~\ref{sec:model} on the hyperplane $\sum y_i=1$,
taking strict inequalities, including $y_i>\alpha$.
Include all permutations, allowing equal coordinates
within a region. Let $\Omega$ denote one of these open
sets in its hyperplane and $k$ its rank. The smaller side
of a bipartition ranges, up to endpoints, over the union
$D$ of the following four disjoint intervals,
\begin{align}
 V^\circ&=(\alpha,(1-\rho)/2+\delta),&
 I^\circ&=(1/4-3\delta/2,1/4+3\delta/2),\notag\\
 U^\circ&=(\rho/2-\delta,1-\rho),&
 C^-&=(1/2-\delta,1/2).                                  \label{eq:D}
\end{align}
We verify coverage in the proof below. In particular $U^\circ$
uses total exponent 1, dropping the $\ex 2$ from \eqref{eq:windows}.

For a function $f$ on $D$ extend it symmetrically by
$f(t)=f(1-t)$ to the reflected intervals. Endpoints
of intervals do not affect the equations almost everywhere.
Put
\begin{equation}\label{eq:ridge}
  \res_k f(\mathbf y)=
   \sum_{\{A,A^c\}} (|A|-1)!\,(|A^c|-1)!\,
         f\left(\sum_{i\in A} y_i\right)-(k-1)! ,
\end{equation}
where the sum is over unordered bipartitions into nonempty
parts. This is the coefficient of a correction on two primes
together with the prime indicator, up to the sign $(-1)^{k-2}$,
as in \eqref{eq:cycles}. Define
\begin{equation}\label{eq:projection}
 f_0=3\ind_{C^-}-\tfrac38\ind_{I^\circ},\qquad
                  l(t)=(t-1/4)\ind_{I^\circ}(t).
\end{equation}

\begin{thm}\label{th:rigid}
Suppose $f$ is locally integrable on the open projections,
including across $1/2$ after reflection.
Then $\res_k f=0$ almost everywhere on each of the four
regions if and only if $f=f_0+\lambda l$ almost everywhere
on $D$ for some real $\lambda$.
\end{thm}

\begin{proof}
The equation for $f_0$ follows from the same counts as
\eqref{eq:old}. The slope contributes only on the quarters,
where $\sum_i(y_i-1/4)=0$. Write $g=f-f_0$ and use the
homogeneous equations for $g$.

\subsect{Working at individual points}
We give a local smoothing argument for these sums of
functions of linear forms. For the more general regularity
and uniqueness problem for ridge functions see Pinkus
\cite{PinkusRidge}. In a given equation the forms from
distinct bipartitions have pairwise nonproportional gradients
on the hyperplane. Indeed, two nonconstant indicator vectors
proportional modulo the constant vector would give identical
or complementary sets.

Use one of the forms as a coordinate $t$ in a small box
inside the region. Integrate the homogeneous equation in
the other coordinates against a smooth compactly supported
function of integral 1. Each other term varies along some
transverse direction and becomes a smooth function of $t$
by convolution with a smooth compactly supported kernel.
This gives a smooth representative for $g$ on the first
projection. The representatives agree on overlaps and
respect reflection. Thus we may evaluate the equations
at interior points, even when some coordinates coincide.

\subsect{Three averages on six coordinates}
For a tuple in the six region let $a_1,a_2,a_3$ be the
averages of $g$ on its six singletons, fifteen pairs and
twenty triples, respectively. All forty-five groupings
into two pairs and two singletons belong to the mixed
region. All fifteen groupings into one pair and four
singletons belong to the five region. Average the corresponding
equations and keep the last equation on the original tuple.
We obtain
\begin{equation}\label{eq:averages}
 \begin{pmatrix}4&5&2\\24&18&8\\144&90&40\end{pmatrix}
 \begin{pmatrix}a_1\\a_2\\a_3\end{pmatrix}=0 .
\end{equation}
For instance, at rank five the four smaller coordinates
supply $24a_1$, the larger one $6a_2$, the six pairs of
small ones $12a_2$ and the four central pairs $8a_3$.
The determinant is 96. Thus all three averages are zero.

The constant tuple gives $g(1/6)=g(1/3)=g(1/2)=0$.
Perturb two of its entries by $h,-h$ with $|h|<\delta$.
The triple sums are $1/2$ or $1/2\pm h$. Reflection
and $a_3=0$ imply $g(1/2+h)=0$, covering the entire
central interval.

\subsect{The unbalanced intervals}
In the mixed region write the larger coordinates as
$s,t=u\pm r$ and the smaller ones as $z,w'=1/2-u\pm h$.
The conditions are
\[
  \rho/2<u<1/2-\alpha,\quad
  |r|+|h|<\delta,\quad 1/2-u-|h|>\alpha .
\]
The two larger coordinates range over
$U_1=(\rho/2-\delta,1/2-\alpha+\delta)$, the smaller ones
over $V^\circ$, and $z+w'$ over $U_2=(2\alpha,1-\rho)$.
Here $U^\circ=U_1\cup U_2$, with $1/3$ interior to both.
The central terms have disappeared, leaving
\begin{equation}\label{eq:mixed}
         2g(s)+2g(t)+2g(z)+2g(w')+g(z+w')=0 .
\end{equation}
Differentiate in $r$ for fixed $u,h$ to get $g'(s)=g'(t)$.
The projected domain of $(s,t)$ is open, so $g'$ is
locally constant on $U_1$. Differentiation in $h$ gives the
same conclusion on $V^\circ$. By connectedness and the
values above we have
\[
 g(\xi)=\mu(\xi-1/3)\quad(\xi\in U_1),\qquad
 g(\xi)=\lambda_1(\xi-1/6)\quad(\xi\in V^\circ).
\]
Set $r=h=0$ in \eqref{eq:mixed}. It follows that
$g(1-2u)=-4(\mu-\lambda_1)(u-1/3)$. On the overlap
of $U_1$ and $U_2$ this forces $\mu=2\lambda_1$, and the
formula on $U_1$ extends to $U_2$.

At rank five take one coordinate $1/3+e$ and the other
four $1/6-e/4$ for small $e$. The equation reduces to
$6(\mu-\lambda_1)e-6\mu e=0$, so $\lambda_1=0$.
This settles $V^\circ$ and $U^\circ$. On the quarters
we are left with $\sum_i g(y_i)=0$. Each coordinate
ranges over $I^\circ$, as seen by taking the other three
equal. Differentiating along two coordinates makes $g$
affine there by the same reasoning, and $g(1/4)=0$.
All the claimed intervals occur. There are no others by
the size analysis of Lemma~\ref{lem:table}.
\end{proof}

\subsect{Stability in mean}
For bounded $f$ put
\[
     \lambda(f)=\frac{\int_D(f-f_0)l}{\int_D l^2},\qquad
     \Pi f=f_0+\lambda(f)l,\qquad
     R(f)=\sum_\Omega\int_\Omega|\res_k f(\mathbf y)|
                                  \dd y_1\cdots\dd y_{k-1} .
\]
\begin{lem}\label{lem:stability}
For fixed $\delta,M$ and $\|f\|_\infty\le M$,
$\|f-\Pi f\|_{L^1(D)}$ tends to zero uniformly as $R(f)\to0$.
\end{lem}
\begin{proof}
From any sequence of bounded functions with residual tending
to zero extract a weak-star convergent subsequence in
$L^\infty(D)$, using separability of $L^1(D)$.
Each term of \eqref{eq:ridge} passes to the limit against
test functions by integration over the fibers. Thus the
limit has the form in Theorem~\ref{th:rigid}.

In the local smoothing argument the averaged residual tends to
zero in local $L^1$. The other averaged terms converge pointwise
by weak-star convergence since their kernels are integrable.
By boundedness they also converge in local $L^1$. It follows
that the isolated term converges strongly there. Covering
compact subintervals by finitely many of the resulting
intervals and using the uniform bound near endpoints gives
strong convergence on $D$. The slope passes to the limit.
This excludes any sequence contradicting the assertion.
\end{proof}

\section{Arbitrary bounded coefficients on two primes}\label{sec:rigidity}

We now characterize all bounded semiprime corrections that
recover the primes in the block model, with the fixed
parameters of \eqref{eq:fixed}. They can vary with $x$ and
with the primes themselves. A weight assigning unrelated
values to nearby pairs has no reason to satisfy the equations
of Section~\ref{sec:equations}. We will show that such variation
can itself be detected by weights passing the block tests.

For $x<n=pq\le2x$ with primes $p<q$ write
\[
      z=n/x,\qquad t=\frac{\log p}{\log n},\qquad
      \norm{F}_x=\frac Lx\sum_{\substack{x<pq\le2x\\p<q}}
                           |F(pq)|.
\]
The sum here and below in this section is over primes.
Values on squares can be ignored. On the rectangle
$1<z\le2,\ \alpha<t<1/2$, take a grid of step $L^{-J}$
in both coordinates starting at the left endpoints,
also cutting at the endpoints of the intervals in \eqref{eq:D}.
Treat interior boundaries by a fixed half-open convention.
A function $f(z,t)$ on pairs is evaluated at these two
coordinates in the norm $\|\cdot\|_x$.

\newpage
\begin{thm}\label{th:arithmeticrigidity}
Let $F=F_x$ be supported on semiprimes and $|F|\le M$.
Then
\begin{equation}\label{eq:recovery}
       \frac Lx\sum_{x<n\le2x} u(n)(P+F)(n)=o(1)
\end{equation}
for every family passing the block tests if and only if the
following approximation property holds.

For every $\eta>0$ there is a fixed integer $J\ge1$ such that
for all sufficiently large $x$ there exists an $f=f_x$ with
$\norm{F-f}_x<\eta$ of the following form.
\begin{enumerate}
\item For $t\le\alpha$ put $f=0$.
\item On $D$ put $f(z,t)=f_0(t)+\lambda_x(z)l(t)$ with
$\lambda_x$ constant on each $z$ interval of the grid.
\item Elsewhere take arbitrary constant values on each
rectangular cell.
\end{enumerate}
The values and slopes must remain bounded by a constant
independent of $\eta,J,x$.
\end{thm}

For instance, on $C^-$ the coefficients must approach 3
in mean absolute difference. On $V^\circ$ and $U^\circ$
they must approach zero in the same sense. The scale of
the grid may depend on the accuracy. The approximation
requirement outside $D$ still excludes fluctuations that
cannot be resolved on any such grid.

\subsect{Counting in the grid}
On $t>\alpha$ the normalized counting measure on the pairs
may be replaced in integrals by
\begin{equation}\label{eq:measure}
       \frac{\dd z\,\dd t}{\sigma t(1-t)},\qquad
                          \sigma=1+\ex z ,
\end{equation}
with error $O_A(L^{-A})$ for all $A$ for bounded functions
constant or affine in $t$ with bounded slopes on each cell
and independent of $z$ within that cell. Absolute values
of such functions are allowed. Indeed replace the two prime
sums by integrals as in Lemma~\ref{lem:group}. A cut on $z$
or $t$ gives an interval with the other prime fixed, and the total
variation grows by at most a fixed power of $L$. The two
exponents to base $x$ are $\sigma t,\sigma(1-t)$, giving
\eqref{eq:measure}. The argument also allows a fixed number
of half-spaces in the exponents and applies with $\alpha/2$
as the lower endpoint.

More generally, products of at most six factors $H$ have
bounded mass after normalization by $L/x$, including their
multiplicities. For a proper nonempty subproduct $m$ the
additional condition that $\log_n m$ lie in an interval
of length $\varepsilon'$ reduces the bound to
$O(\varepsilon'+L^{-A})$ for every $A$. Open the factors
into lists of primes and apply the same prime number
theorem argument. On the section of normalized exponents
of sum 1 the subsum is nonconstant, and every exponent
is at least $\alpha/2$. This gives the bound by integration.
The same reasoning applies to a strip about any fixed
hyperplane proper in the section.

A point about uniformity will be useful. In applying
Definition~\ref{def:tests} we cannot immediately impose
$m\le n^{t_0}$ for variable $t_0$. Divide the $z$ intervals
further into intervals of length at most $L^{-B'}$ and
freeze $n^{t_0}$ at one endpoint. The displacement in
$\log_n m$ is $O(L^{-B'-1})$ for each cut, so the total
normalized error for $O(L^J)$ cuts in that coordinate
is $O(L^{J-B'-1})+O_A(L^{-A})$. To see this, take the
whole strip about each original cut, across all $z$ intervals.
The resulting restrictions have fixed monomial exponents
and the number of cells is at most polynomial in $L$.

\subsect{Necessity of approximation by cell averages}
Assume \eqref{eq:recovery}. On semiprimes with $p\le x^\alpha$
any weight of modulus at most 1, extended by zero, passes
the tests, since no factorization by $H$ is possible.
Taking the sign of $F$ shows that this part of $F$ has
negligible norm in the sense $o(1)$. Replacing the cutoff
by $t\le\alpha$ costs $O_M(1/L)$ by \eqref{eq:measure}.

On $t>\alpha$ let $f_{x,J}$ be the empirical cell averages
of $F$, taking zero on empty cells and also on $t\le\alpha$.
We claim that
\begin{equation}\label{eq:cell}
                  \inf_J\limsup_{x\to\infty}
                         \norm{F-f_{x,J}}_x=0 .
\end{equation}
Otherwise choose $J\to\infty$ and a strictly increasing
sequence $x_J\to\infty$ along which the norms stay bounded
below. Take
\[
                  u_{x_J}=(F-f_{x_J,J})/(2M+1)
\]
on the pairs with $t>\alpha$, and zero elsewhere, including
at the other values of $x$. Only the one-factor and
two-factor tests can contribute. For either order at
rank two, each complete cell cancels. A monomial cut
becomes $(a'+b't)(1+\ex z)\le c$ with fixed $a',b'$
and variable $c$. If $b'\ne0$, its boundary cells lie in
a strip of width $O_{a',b'}(L^{-J})$ in the two exponents
to base $x$. Integrating at fixed $z$ by \eqref{eq:measure}
bounds their normalized mass by
$O_{a',b',A}(L^{-J}+L^{-A})$ for every $A$.
For $b'=0$ use an interval in $z$ or a constant condition.
These estimates do not require a fixed $J$, as we have
counted a whole strip, independently of the number of cells.
Thus the family passes the tests. But its pairing in
\eqref{eq:recovery} on the sequence is the normalized sum
of squares of the deviations from the cell averages on
$t>\alpha$, divided by $2M+1$. By Cauchy's inequality
and the bounded mass there it stays bounded away from zero.
This proves \eqref{eq:cell}.

\subsect{Necessity of the equations}
Fix $J$ and write $f_z(t)=f_{x,J}(z,t)$ with reflection
in $t$. For each of the four regions $\Omega$ use
\eqref{eq:integer} with $k$ labels, giving weight 1 to
the discrete partition only. Put
\[
  \Sigma=\sum_i y_i,\qquad z=x^{\Sigma-1},\qquad
                   \theta_i=y_i/\Sigma .
\]
Require that $\mathbf y$ lie in the actual retained region
for $1<\Sigma\le1+\ex 2$ and $\boldsymbol\theta$ in
the corresponding open region $\Omega$ of sum 1.
On this symmetric set take
\begin{equation}\label{eq:choice}
    h_k(\mathbf y)=(-1)^{k-2}
                       \operatorname{sgn}(\res_k f_z(\boldsymbol\theta)),
\end{equation}
and zero elsewhere, with $\operatorname{sgn}(0)=0$.
Here $f_z$ is a step function and its endpoint values can
be used in computing the sum. All cuts in \eqref{eq:choice}
come from $L^{O_J(1)}$ half-spaces in the $y_i$ since the
grid in $z$ becomes a grid in $\Sigma$. Thus the variation
bounds of Section~\ref{sec:grouping} apply. Lemma~\ref{lem:group}
gives the block tests. The resulting weight $u$ is bounded
by an absolute constant independent of $J,x$, so we may
divide by that constant to apply \eqref{eq:recovery}.

Before this division its normalized pairing with
$P+f_{x,J}$ is
\begin{equation}\label{eq:pairing}
  \frac1{k!}\int_1^2\int_{\Omega}
       |\res_k f_z(\boldsymbol\theta)|
       \frac{\dd\theta_1\cdots\dd\theta_{k-1}\,\dd z}
            {\sigma\prod_i\theta_i}+o_J(1).
\end{equation}
Indeed, use the integration for one and two prime groups
following Lemma~\ref{lem:group}. A single prime carries
coefficient $(-1)^{k-1}(k-1)!$ and the bipartitions give
$(-1)^{k-2}$ times the sum in \eqref{eq:ridge}.
The sign in \eqref{eq:choice} gives the absolute value.
The change of variables is
\[
 \frac Lx\,x^{\sum y_i}\prod_i\frac{\dd y_i}{y_i}
       =\frac{\dd\theta_1\cdots\dd\theta_{k-1}\,\dd z}
              {\sigma\prod_i\theta_i}.
\]
The condition on the actual $\mathbf y$ removes at most a
neighborhood of thickness $O(1/L)$ of the boundaries of
$\Omega$, with bounded integrand. The arguments of $f_z$
have been kept exact even if the grid is finer than
this neighborhood.

Apply \eqref{eq:recovery} and bound the error from replacing
$F$ by $f_{x,J}$ by the norm of the difference times the
uniform weight bound. Summing \eqref{eq:pairing} over the
four regions gives
\[
 \limsup_{x\to\infty}\int_1^2 R(f_z)\dd z
        \ll_\delta\limsup_{x\to\infty}\norm{F-f_{x,J}}_x,
\]
with a constant independent of $J$. By \eqref{eq:cell} and
Lemma~\ref{lem:stability} we can make the limiting upper
mean of $\|f_z-\Pi f_z\|_{L^1(D)}$ arbitrarily small. For
this implication separate the $z$ for which $R(f_z)$ exceeds
a small fixed threshold and use boundedness on that part.
The replacement by $\Pi f_z$ on $D$ costs at most a constant
times this mean in the empirical norm, up to $o_J(1)$,
by \eqref{eq:measure}. The slope is bounded in terms of
$M,\delta$ and is constant on each $z$ interval. This proves
the required approximation.

\subsect{Sufficiency}
For a fixed approximation expand the two primes by
\eqref{eq:log}, using a factor $1/2$ for the two orders
and the symmetric extension of $f$ in the second coordinate.
Indeed for $t>\alpha$ both primes exceed $x^\alpha$.
The cost of prime squares is negligible. For terms outside
the retained regions approximate the affine terms in $t$
by step functions with uniform error $O(L^{-1})$. Freeze
the cuts as above with $B'>J+2$. The block tests apply
with savings chosen after the grid sizes. This gives
normalized error $o(1)$ outside the regions.

Inside a retained region divide the exponents by $\log_x n$.
The resulting tuple belongs to the corresponding open region
of sum 1 except possibly within $O(1/L)$ of its boundaries.
The cost of these strips is $o(1)$ by the preceding counting
argument. A nonconstant form on the section remains
nonconstant on opening each block into primes, since
the blocks are disjoint and nonempty. On the interior
the coefficient of $P+f$ vanishes by
Theorem~\ref{th:rigid}, with the same slope for all
bipartitions of a given integer. Endpoint sets can also
be included in the discarded strips. The limiting upper
absolute value in \eqref{eq:recovery} is therefore at
most $\eta$. This proves Theorem~\ref{th:arithmeticrigidity}.

\subsect{At the sharp lower limit near the quarter}
Suppose in addition $F\ge-3/8$ for $t\in I^\circ$.
The same conclusion below holds with the constraint
on $T*P$ in \eqref{eq:caps} for $D_0=3/8$, as changing the
base from $n$ to $x$ moves the endpoints by $O(1/L)$
and costs $O_M(1/L)$ in the norm by \eqref{eq:measure}.
For any approximation in the theorem the integral in $t$
over $I^\circ$ of the deficit below $-3/8$ is
$|\lambda_x(z)|(3\delta/2)^2/2$. By \eqref{eq:measure}
and the approximation error, the mean of $|\lambda_x|$
is $O_\delta(\eta)+o_J(1)$. Consequently the slope may
be dropped at a cost tending to zero as $\eta\to0$.
In this case the two coefficients in \eqref{eq:old}
are forced in mean absolute difference on the whole
of $D$.

The necessity here is for recovery from the block tests
alone at fixed $\delta$. It places no requirement of this
kind on a proof using further arithmetic information
about the moduli.

\subsect{Acknowledgement}
I thank Runbo Li for drawing my attention to the question of
which products of primes would suffice for distribution beyond
the square root in a fixed residue class.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature searches, code
and internal reviews. The supplement \texttt{partitions.py}
checks the finite counts and \texttt{PrimeTransfers.lean}
checks selected identities and inequalities. The analytic
arguments lie outside these checks. The proofs are proposed
arguments. No part is claimed to have been verified and
understood by a human.

\end{document}